\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.96in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Spin-glass order forces a bond response to weak fields in two dimensions},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, spin glass, site overlap, bond overlap, weak field, disorder chaos}}
\newcommand{\E}{\mathbb E}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\dist}{dist}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Spin-glass order forces a bond response\\to weak fields in two dimensions}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026}
\begin{document}
\maketitle
\begin{center}\small\DOI{10.5281/zenodo.25121535}\end{center}
\begin{abstract}
Consider the Edwards--Anderson model on a free square with independent standard Gaussian or fair sign couplings at a fixed positive temperature. Suppose the mean squared site overlap at zero field stays bounded away from zero along a sequence of squares. We prove that a uniform field of strength one over the side length then changes the bond means by a total expected squared amount at least proportional to the side length. Even in this weak uniform field, reversing the couplings across the boundary of one deterministic ball gives the same linear lower bound up to a constant on bonds deep inside it. We also obtain lower bounds for independent site field resampling and for bond noise in a common field. The proof counts paths required by gauge symmetry in a joint expansion of the log partition function. Whether the order hypothesis holds remains open.
\end{abstract}

\section{Introduction}

Reverse the signs of all the couplings crossing the boundary of a ball. At zero field this operation leaves every bond mean strictly inside the ball unchanged, since flipping the spins in the ball restores the original Hamiltonian. A field breaks this symmetry. Can a field of order $L^{-1}$ force a disorder-averaged squared response of bond means at distances of order $L$ from the cut in a square of side $L$?

Let $\Lambda=\{1,\ldots,L\}^2$ with free boundary, $N=L^2$ and $E$ the nearest-neighbor edge set. The couplings $J_e$ are independent, either all standard normal or all uniform on $\{-1,1\}$. For $\sigma\in\{-1,1\}^\Lambda$ set $X_{xy}=\sigma_x\sigma_y$. Fix $0<\beta<\infty$ and take the Gibbs weight
\begin{equation}\label{eq:model}
 \exp\Big\{\beta\sum_{e\in E}J_e X_e+h\sum_{i\in\Lambda}z_i\sigma_i\Big\}.
\end{equation}
The field amplitude $h$ is in the exponent. Write $m_e(J,z)=\av{X_e}$ for the thermal bond mean and $\mathbf 1$ for the uniform field profile. At zero field let
\[
 Q_0=\E\left\langle\left(\frac1N\sum_i \sigma_i\tau_i\right)^2\right\rangle_0
 =\frac1{N^2}\sum_{i,j}\E\av{\sigma_i\sigma_j}_0^2 ,
\]
where $\sigma,\tau$ are independent Gibbs samples at the same couplings. Balls use graph distance in $\Lambda$ and may meet its boundary. Let $J^{\partial B}$ reverse the signs of the couplings with exactly one endpoint in $B$. Distance from an edge to a set means the smaller of the two endpoint distances.

\begin{theorem}\label{th:ball}
Suppose $Q_0\ge q>0$ along a sequence $L\to\infty$. Take $h=1/L$. For each fixed sufficiently small $\delta>0$ depending only on $q$, put $k=\lfloor\delta/h\rfloor$. For all sufficiently large sizes in the sequence there is a deterministic ball $B$ of radius $\lfloor3k/2\rfloor$ such that
\begin{equation}\label{eq:ball}
 \sum_{\dist(e,B^c)\ge k}
 \E\left[\big(m_e(J,\mathbf 1)-m_e(J^{\partial B},\mathbf 1)\big)^2\right]\ \ge\ c_{\beta,q}\,\delta^3/h .
\end{equation}
Also
\begin{equation}\label{eq:on}
 \sum_{e\in E}\E\left[\big(m_e(J,\mathbf 1)-m_e(J,0)\big)^2\right]\ge c_{\beta,q} N h .
\end{equation}
For Gaussian bonds both conclusions hold more generally along any $h\downarrow0$ with $Nh^2\ge(\log 4)/3$ on the sequence.
\end{theorem}

Constants denoted by $c_{\beta,q}$ are positive and may change from line to line. At $h=1/L$ the two lower bounds grow linearly in $L$. The ball is chosen before observing the couplings. Equation~\eqref{eq:ball} concerns an expectation over the disorder and makes no assertion about the probability of a large response in one realization. The premise of the theorem is open at low positive temperature.

\paragraph{Method.}
By a gauge transformation we can randomize the signs of a uniform field. We expand the log partition function jointly in the bonds and the fields. Each field coordinate appearing once and separated from every other occupied field site by more than $4k$ in graph distance requires a path of bonds in that term. On an initial segment of the path the reversal of a neighborhood of each measured bond detects the term. Theorem~\ref{th:comparison} uses the same path for a separate lower bound under bond noise. To make the neighborhood common to many bonds we group them by location and choose a cell by averaging. The input from site order is a lower bound on the sum of squared site magnetizations in the weak field.

\paragraph{Related work.}
Aguilar-Janita et al.~\cite{small} study the $N^{-1/2}$ field scale through site overlaps, an ultrametric description and simulations. Krzakala et al.~\cite[pp.~3--4]{torus} investigate the penetration of a change in boundary conditions in a field via a plane of reversed bonds on a three-dimensional torus at zero temperature. The cut in \eqref{eq:ball} bounds a set of vertices, so its effect on the measured bonds vanishes identically at zero field. Chatterjee \cite[Theorem 3]{ground} gives a lower bound on the boundary of the overturned set under a random perturbation of ground-state couplings.

The spectral argument uses the gauge restriction on Hermite supports in the spirit of \cite[\S2.1]{ground} and Chen, Kim and Sen \cite[Lemmas 2.1 and 2.2]{cks}. We use both the bond and the field indices of the log partition function and count many disjoint path segments within a coefficient. Auffinger and Chen \cite[Example 5]{ac} treat thermal concentration of overlap observables with separate noise in the bonds and the fields. Here we bound the change in the mean bond overlap. Section~\ref{sec:input} also uses the Gaussian variance concavity and weak-field estimate of \cite[Theorems 2 and 7]{variance}.

\section{A finite-volume inequality}\label{sec:compare}

In this section $z_i$ are independent standard Gaussians or independent fair signs, independently of the bonds. The choice of site law is independent of the choice of bond law. At any $h>0$ set
\[
 m_i=\av{\sigma_i},\qquad M=\frac1N\sum_i\E m_i^2,\qquad
 W=\frac1N\sum_{e\in E}\E_J\Var_z m_e(J,z).
\]
Thus $M$ is the mean site overlap with the same bonds and fields in the two samples. Keeping the bonds fixed and resampling the fields independently reduces the mean bond overlap, normalized per site, by $W$.

For each $e$ choose an endpoint $x_e$ and a deterministic set $B_e$ with
\begin{equation}\label{eq:sets}
 B(x_e,k)\subseteq B_e\subseteq B(x_e,2k),\qquad k\ge2\ \text{an integer}.
\end{equation}
Here $B(x,k)$ is the closed ball. Write $z^B$ for the profile with signs reversed on $B$. With $t>0$, take the bond pairs $(J_e,J_e^t)$ independent over $e$ and independent of the site fields, jointly normal of correlation $e^{-t}$ for Gaussian bonds. For signs keep each bond with probability $e^{-t}$ and otherwise replace it by an independent fair sign. Set
\begin{align*}
 T_k&=\frac1{4N}\sum_e\E\big(m_e(J,z)-m_e(J,z^{B_e})\big)^2,\\
 D_h(t)&=\frac1{2N}\sum_e\E\big(m_e(J,z)-m_e(J^t,z)\big)^2 .
\end{align*}
In particular $D_h(t)$ is the loss in mean bond overlap under bond noise with the site fields shared. We suppress the size $L$ in this notation.

\begin{theorem}\label{th:comparison}
Let $b_\beta=\beta$ for Gaussian bonds and $b_\beta=e^{2\beta}\sinh(2\beta)/2$ for signs. For every choice in \eqref{eq:sets},
\begin{equation}\label{eq:path}
 \frac{k h^2}{2}\big(M-200 h^2k^2\big)
 \le b_\beta^2\min\left\{T_k,\frac{D_h(t)}{1-e^{-t(k-1)}}\right\}.
\end{equation}
In addition,
\begin{equation}\label{eq:upper}
 T_k\le W\le\frac1N\sum_e\E\big(m_e(J,z)-m_e(J,0)\big)^2.
\end{equation}
\end{theorem}

\paragraph{Two gauge changes.}
For fair site signs, $M,T_k,D_h(t)$ and the last expression of \eqref{eq:upper} have the same values with $z=\mathbf 1$. Indeed replace $\sigma_i$ by $z_i\sigma_i$ and both bond arrays on $ij$ by their products with $z_i z_j$. The joint bond law is preserved, and squaring removes the sign on each difference. This familiar reduction for symmetric bonds also appears in \cite[after (18)]{nish}. The definition of $W$ retains random fields. For either site law, flipping spins in $B_e$ instead gives
\begin{equation}\label{eq:cut}
 m_e(J,z^{B_e})=m_e(J^{\partial B_e},z),
\end{equation}
because both endpoints of $e$ lie in $B_e$. This second transformation keeps the original field amplitudes.

\subsection*{Isolated field coordinates}

Write $F=\log Z$ for \eqref{eq:model}. Expand $F$ in the orthonormal product basis of the variables $(J,z)$. Use normalized probabilists' Hermite polynomials for each Gaussian coordinate and the functions $1,x$ for each sign. Let $f_{a,d}$ denote the coefficient with bond indices $a$ and site indices $d$. Indices on signs are zero or one. The log partition function grows at most linearly, so Parseval applies. Gaussian differentiation lowers the index by one with factor the square root of the original index. This follows by integration by parts against polynomials, with the derivatives used below bounded at fixed volume. For a sign coordinate, half the original value minus half its flipped value projects onto the terms involving that sign. Write $\delta_i$ for this operator at a site and $\delta_e$ at a bond.

Call $i$ marked for $d$ if $d_i=1$ and $d_j=0$ at every other site within distance $4k$ of $i$. Let $n(d)$ count the marked sites.

\begin{lemma}\label{lem:mark}
For either field law,
\[
 \sum_{a,d} n(d) f_{a,d}^2 \ge Nh^2(M/2-100 h^2 k^2).
\]
\end{lemma}

\begin{proof}
For Gaussian fields the sum weighted by $\sum_i d_i$ equals $Nh^2 M$, since $\partial_{z_i}F=h m_i$. At site $i$ discard terms with $d_i\ge2$ at a cost bounded by the sum weighted by $d_i(d_i-1)$. This is $\E(\partial_{z_i}^2 F)^2\le h^4$. For each distinct neighbor $j$ within $4k$ discard terms occupying both sites at cost at most the sum weighted by $d_i d_j$. This equals $\E(\partial_{z_i}\partial_{z_j} F)^2\le h^4$, because the derivative is $h^2$ times a thermal covariance of signs.

For sign fields the sum weighted by $d_i$ is $\E(\delta_i F)^2$. Taylor expansion from the current physical field $h z_i$ to its negative gives
$|\delta_i F-h z_i m_i|\le h^2$ since the second derivative in the physical field is at most one. Thus $\E(\delta_i F)^2\ge h^2\E m_i^2/2-h^4$. For $j\ne i$ integrating the mixed covariance over the two field intervals gives $|\delta_i\delta_j F|\le h^2$. Squaring bounds the cost for a nearby occupied pair as before. In both cases there are at most $(8k+1)^2\le81k^2$ sites within distance $4k$ including $i$. Summing proves the lemma.
\end{proof}

\subsection*{Counting bond segments}

\begin{proof}[Proof of Theorem~\ref{th:comparison}]
Changing the spin at one vertex changes the signs of all incident couplings and of its field in the exponent. The partition function is unchanged under this simultaneous sign change of the parameters. By parity of the basis functions, for every nonzero coefficient the graph of edges with odd $a_e$ has odd-degree vertices exactly where $d_i$ is odd.

Each component containing a marked site $i$ therefore contains another odd-degree vertex. Along a simple path to one such vertex select the first $k$ edges. The path is long enough by isolation. All endpoints of the selected edges lie within distance $k$ of $i$. The selected segments for distinct marked sites are disjoint. For each selected $e$, the set $B_e$ contains $i$, and every vertex of $B_e$ is within distance $3k$ of $i$. Thus $i$ is the only occupied field coordinate in $B_e$. In particular the basis term is odd under $z\mapsto z^{B_e}$.

For Gaussian bonds put $G_e=\partial_{J_e}F=\beta m_e$. For sign bonds put
\[
 G_e=\delta_e F=-\tfrac12\log\big(\cosh(2\beta)-J_e m_e\sinh(2\beta)\big),
\]
using the ratio of the two partition functions. At fixed $J_e$ this function of $m_e$ is $b_\beta$-Lipschitz. For either law, each coefficient selecting $e$ contributes at least $f_{a,d}^2$ to the squared norm of $G_e$. Indeed it survives the projection for signs and gets a squared multiplier $a_e\ge1$ for Gaussians. Distinct terms for a fixed $e$ remain orthogonal.

By Lemma~\ref{lem:mark} the sum of these contributions over all $e$, divided by $N$, is at least the left side of \eqref{eq:path}. Oddness in $B_e$ bounds it above by
\[
 \frac1{4N}\sum_e\E\big(G_e(J,z)-G_e(J,z^{B_e})\big)^2
 \le b_\beta^2 T_k .
\]
For the second comparison apply bond noise to $G_e$, omitting the measured bond $e$ in the sign case only. Each selected coefficient has total degree at least $k-1$ in the noised coordinates. In the Gaussian case differentiation removed one degree, and in the sign case the omitted variable accounted for one degree. A term of degree $j$ in these coordinates contributes its squared coefficient times $1-e^{-tj}$ to half the expected squared difference. This is immediate for signs and follows for Gaussians by conditioning the generating function $\exp(sJ-s^2/2)$ of a single coordinate. Hence the selected contributions have multiplier at least $1-e^{-t(k-1)}$. The Lipschitz bounds compare the difference for $G_e$ to that for $m_e$. Restoring noise on $e$ for signs can only increase the cost for $m_e$ by the same spectral formula. This proves \eqref{eq:path}.

Finally the projection of $m_e$ onto the functions odd under $z\mapsto z^{B_e}$ is part of its centered component in the field variables at fixed bonds. The conditional mean minimizes mean squared error. These two facts give \eqref{eq:upper}.
\end{proof}

\section{From zero-field order to magnetization}\label{sec:input}

\begin{lemma}\label{lem:mag}
For both laws of the bonds and both choices of field law, at $h=N^{-1/2}$ we have $M\ge c Q_0$ for a universal $c>0$. For Gaussian bonds and $0<h\le1$ with $Nh^2\ge(\log 4)/3$,
\begin{equation}\label{eq:gauss}
 M\ge 4^{-4/3} Q_0-C h .
\end{equation}
The error term can be omitted when the fields too are Gaussian.
\end{lemma}

\begin{proof}
For Gaussian fields write $M(s)$ temporarily for the response at variance $s=h^2$, and $Q(s)$ for the mean squared site overlap there. For clarity we give the short part of the argument of \cite[Theorem 7]{variance} which works for arbitrary fixed bonds. Let $m$ and $C$ be the spin mean vector and covariance matrix at fixed fields. Differentiating a Gaussian average in $s$ amounts to applying half the field Laplacian to the integrand by Gaussian integration by parts. The spin means have bounded field derivatives of each order. Since the first and second derivatives of $m_i$ in the $j$th physical field are $C_{ij}$ and $-2m_j C_{ij}$, we obtain
\[
 NM'(s)=\E[\tr C^2-2m^\top C m],\qquad
 N^2 Q(s)=\E[\tr C^2+2m^\top C m+\|m\|^4].
\]
The second identity expands the squared entries of $C+mm^\top$. Using $m^\top C m\le(N-\|m\|^2)\|m\|^2$ gives $M'\ge N(Q-4M)$. For any fixed pair the multiplier of its zero-field probability is
\[
 \frac{\exp(\sqrt s\,z\cdot(\sigma+\tau))}
 {\av{\exp(\sqrt s\,z\cdot\sigma')}_0^2}.
\]
Its mean over $z$ is at least $e^{-Ns}$ by Jensen. Indeed the mean log numerator is zero and the mean log denominator is at most $Ns$ since the expectation before squaring is $e^{Ns/2}$. Thus $Q(s)\ge e^{-Ns}Q_0$ after averaging also over bonds. Integrating from $M(0)=0$ yields
\[
 M(s)\ge \tfrac13(e^{-Ns}-e^{-4Ns})Q_0 .
\]
This proves the bound at $Ns=1$ for either bond law. For Gaussian bonds $M(s)$ is nondecreasing by joint concavity in the variances \cite[Theorems 2 and 7]{variance}. Evaluation at $Ns=(\log 4)/3$ proves the stronger claim.

For sign fields and fixed bonds put $p=\tanh h$ and
$D=\av{\prod_j(1+p z_j\sigma_j)}_0$. Then
$\E_z Dm_i z_j=p\av{\sigma_i\sigma_j}_0$. For every deterministic vector $v$,
\[
 \E_z D^2(v\cdot z)^2\le e^{Np^2}(1+4Np^2)\|v\|^2 .
\]
Indeed for a fixed pair $\sigma,\tau$ drawn at zero field the product tilt has mass $\prod_j(1+p^2\sigma_j\tau_j)\le e^{Np^2}$. After normalization the signs are independent with means $p(\sigma_j+\tau_j)/(1+p^2\sigma_j\tau_j)$ of modulus at most $2p$. Bound the variance and squared mean of the linear form and integrate over the pair. Taking $v$ to be row $i$ of the zero-field correlation matrix and applying Cauchy--Schwarz to $\E_z Dm_i(v\cdot z)$ now gives, after summing and averaging,
\[
 M\ge \frac{Np^2 e^{-Np^2}}{1+4Np^2}Q_0 .
\]
At $h=N^{-1/2}$, $\tanh^2(1)\le Np^2\le1$.

Finally let the bonds be Gaussian and denote the pressures per site for sign and Gaussian fields of amplitude $a$ by $f_S(a),f_G(a)$. Replace one field at a time and expand through third order about zero in that coordinate. The moments agree through order three and the fourth derivative in the physical field is bounded by a universal constant divided by $N$ since it is a single-spin cumulant divided by $N$. Thus $|f_S(a)-f_G(a)|\le C a^4$. Both pressures are convex in $a$, and $0\le f_G''\le1$ by \cite[Theorem 2]{variance} in the common singleton direction. Bracket $f_S'(h)$ by secants of step $h^2$ and compare to the Gaussian secants. The replacement error divided by the step and the Gaussian derivative error are both $O(h^2)$.

Integration by parts gives $f_G'(h)=h(1-M_G)$, using subscripts for the two field laws. For sign fields condition on all but one field sign. The spin mean there is $\tanh(b+h z_i)$ for some $b$ independent of that sign. Half the difference of the two values of $\tanh$ equals $h$ times the average of the two endpoint derivatives up to $O(h^3)$, uniformly in $b$, by Taylor expansion. Consequently $f_S'(h)=h(1-M_S)+O(h^3)$ and $|M_S-M_G|\le C h$. This proves \eqref{eq:gauss}.
\end{proof}

\section{A single ball and tests for absence of order}

\begin{proof}[Proof of Theorem~\ref{th:ball}]
Use fair site signs. Under the hypotheses of Theorem~\ref{th:ball}, Lemma~\ref{lem:mag} supplies a lower bound $M\ge c q$ with a universal $c>0$ for all sufficiently large sizes. Fix $0<\delta\le\delta_0(q)$, choosing $\delta_0$ small enough that $200\delta_0^2\le cq/2$ and $k\le L$ in both regimes. For $2h\le\delta$ we have $k\ge2$ and $kh\ge\delta/2$. By \eqref{eq:path} and \eqref{eq:upper},
\begin{equation}\label{eq:scales}
 W\ge T_k\ge c_{\beta,q}\delta h,\qquad
 D_h(h)\ge c_{\beta,q}\delta^2 h ,
\end{equation}
since $1-e^{-h(k-1)}\ge h(k-1)/2\ge\delta/8$ for $\delta_0\le1$. The same bounds hold for Gaussian site fields. With fair signs, take $\delta=\delta_0$ in the first bound and use the uniform-field interpretation of the last expression in \eqref{eq:upper} to get \eqref{eq:on}.

For \eqref{eq:ball}, partition the lattice into cells of side $\lfloor k/4\rfloor+1$, shortening the last intervals as needed. There are at most $25N/k^2$ cells since $k\le L$. Choose one vertex of each cell as center and take its ball of radius $\lfloor3k/2\rfloor$. For every edge whose chosen endpoint is in this cell use that same ball as $B_e$. Since the cell diameter is at most $\lfloor k/2\rfloor$, the ball contains $B(x_e,k)$ and is contained in $B(x_e,2k)$. Both endpoints of the edge are at distance at least $k$ from the complement.

The expectations in $4NT_k$ sum to at least $c_{\beta,q}\delta h N$. One cell contributes at least $c_{\beta,q}\delta h k^2\ge c'_{\beta,q}\delta^3/h$. The cell can be selected using these expectations alone. Apply the uniform-field gauge change and \eqref{eq:cut}, then include the remaining edges at distance at least $k$ by nonnegativity. This proves \eqref{eq:ball}.
\end{proof}

\begin{corollary}\label{cor:test}
For either bond law, $Q_0\to0$ if $L W\to0$ or $L D_h(h)\to0$ at $h=1/L$. For Gaussian bonds it also suffices that
\[
 \liminf_{h\downarrow0}\limsup_{L\to\infty}\frac{W}{h}=0
 \quad\text{or}\quad
 \liminf_{h\downarrow0}\limsup_{L\to\infty}\frac{D_h(h)}{h}=0 .
\]
Either site law may be used. In each criterion one may replace $W$ by the upper bound in \eqref{eq:upper}.
\end{corollary}

\begin{proof}
If $Q_0$ fails to tend to zero, take a subsequence with $Q_0\ge q>0$. The first assertion follows from \eqref{eq:scales} with $\delta$ fixed. For Gaussian bonds fix $\delta$ in the same way. For each sufficiently small fixed $h>0$ the condition $Nh^2\ge(\log4)/3$ holds eventually on the subsequence and the error in \eqref{eq:gauss} is at most $4^{-4/3}q/2$. Thus \eqref{eq:scales} holds there with constants independent of $h$. Taking the limits in the displayed order proves the claim.
\end{proof}

The bond noise test in \cite[Theorem 6]{site} is at zero site field. Here the amplitude of a common field tends to zero together with the noise time. A direct upper estimate in either of the new tests at low temperature remains open.

\end{document}